\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Sharp pointwise bounds for Lebesgue functions and Erd\H{o}s Problem 1132},
  pdfauthor={Qiyuan Gu}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\DeclareMathOperator{\supp}{supp}
\newcommand{\R}{\mathbb R}

\title{Sharp pointwise bounds for Lebesgue functions\\
and Erd\H{o}s Problem 1132}
\author{Qiyuan Gu}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For each \(n\), let \(\lambda_n\) be the Lebesgue function of Lagrange
interpolation at \(n\) arbitrary distinct nodes in \([-1,1]\).
We answer both questions of Erd\H{o}s Problem 1132.
First,
\[
 \limsup_{n\to\infty}\frac{\lambda_n(x)}{\log n}\ge\frac2\pi
 \qquad\text{for almost every }x\in(-1,1).
\]
Second, the points \(x\in(-1,1)\) at which
\(\lambda_n(x)>(2/\pi)\log n-C(x)\) for infinitely many \(n\), with
some finite \(C(x)\), form a dense set. This improves a recent theorem
of Tao, in which \(C(x)\) is replaced by an arbitrary function
\(\omega(n)\to\infty\).
We also show that \(C(x)\) cannot be replaced by an absolute constant:
for every \(M>0\) there are nodes such that, at every \(x\in(-1,1)\),
\(\lambda_n(x)\le(2/\pi)\log n-M\) for all sufficiently large \(n\).
All results are formalized in Lean 4.
\end{abstract}

\section{Introduction}

For each \(n\ge1\), let
\[
 -1\le x_{1,n}<\cdots<x_{n,n}\le1
\]
be \(n\) distinct nodes. No relation between different rows of this
triangular array is assumed. The node polynomial, the fundamental
polynomials of Lagrange interpolation, and the Lebesgue function of
the \(n\)-th row are
\begin{align*}
 P_n(x)&=\prod_{k=1}^n(x-x_{k,n}),\\
 \ell_{k,n}(x)&=\frac{P_n(x)}{(x-x_{k,n})P_n'(x_{k,n})},
 &\lambda_n(x)&=\sum_{k=1}^n|\ell_{k,n}(x)|.
\end{align*}

Erd\H{o}s \cite{Erdos1961} proved that
\(\max_{[-1,1]}\lambda_n>(2/\pi)\log n-c_1\) for every choice of the
nodes, with an absolute constant \(c_1\); for the Chebyshev nodes the
maximum is at most \((2/\pi)\log n+c_2\).
In \cite[p.~68]{Erdos} he turned to the size of \(\lambda_n\) at a
fixed point. For an arbitrary triangular array, he stated that the set
of points \(x\) with
\begin{equation}\label{eq:erdos-limsup}
 \limsup_{n\to\infty}\frac{\lambda_n(x)}{\log n}\ge\frac2\pi
\end{equation}
is everywhere dense, and he asked two questions: whether
\eqref{eq:erdos-limsup} holds for almost every \(x\), and whether for
every array there is a point \(x\in(-1,1)\) such that
\begin{equation}\label{eq:erdos-additive}
 \lambda_n(x)>\frac2\pi\log n-c
\end{equation}
for infinitely many \(n\). These two questions are
Erd\H{o}s Problem~1132 \cite{Bloom}. We answer both.

\begin{theorem}\label{thm:main}
For every triangular array of distinct nodes as above, the following
statements hold.
\begin{enumerate}
\item[(i)] The set of points \(x\in(-1,1)\) for which there is a finite
constant \(C(x)\) such that
\begin{equation}\label{eq:main-additive}
 \lambda_n(x)>\frac2\pi\log n-C(x)
\end{equation}
for infinitely many \(n\) is dense in \((-1,1)\).
\item[(ii)] For Lebesgue almost every \(x\in(-1,1)\),
\begin{equation}\label{eq:main-ae}
 \limsup_{n\to\infty}\frac{\lambda_n(x)}{\log n}\ge\frac2\pi.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:nonuniform}
For every \(M>0\), there is a triangular array of distinct nodes in
\((-1,1)\) with the following two properties.
\begin{enumerate}
\item[(i)] For every \(x\in(-1,1)\),
\begin{equation}\label{eq:eventual-upper}
 \lambda_n(x)\le\frac2\pi\log n-M
 \qquad(n\ge n_0(x)).
\end{equation}
\item[(ii)] For every finite \(C\), the set
\begin{equation}\label{eq:GC}
 G_C=\left\{x\in(-1,1):
 \lambda_n(x)>\frac2\pi\log n-C
 \text{ for infinitely many }n\right\}
\end{equation}
is not dense in \((-1,1)\).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main}(ii) answers the first question of Erd\H{o}s.
Theorems~\ref{thm:main}(i) and~\ref{thm:nonuniform} answer the second.
For every array, \eqref{eq:erdos-additive} holds for infinitely many
\(n\) at every point of a dense set, with a constant depending on the
point. By Theorem~\ref{thm:nonuniform}(i), no constant works for all
arrays. By Theorem~\ref{thm:nonuniform}(ii), there are arrays for
which no single constant works on a dense set of points.

The proof of Theorem~\ref{thm:main}(ii) also gives large values of
\(\lambda_n\) on every set of positive measure, in every row with \(n\)
large.

\begin{corollary}\label{cor:positive-measure}
Let \(E\subset(-1,1)\) be measurable with \(|E|>0\), and let
\(0<c<2/\pi\). For every triangular array and all sufficiently large
\(n\), there is \(x\in E\) such that \(\lambda_n(x)>c\log n\).
\end{corollary}

\subsection{Earlier results}

The Lebesgue constant \(\max_{[-1,1]}\lambda_n\) is at least of order
\(\log n\) for every choice of nodes, by a theorem of Faber
\cite{Faber}. Bernstein \cite{Bernstein} obtained the lower bound
\((2/\pi-o(1))\log n\), Erd\H{o}s and Tur\'an \cite{ErdosTuran}
improved the error term to \(O(\log\log n)\), and Erd\H{o}s
\cite{Erdos1961} to \(O(1)\). V\'ertesi \cite{Vertesi1990} determined
the smallest possible Lebesgue constant up to an error
\(O((\log\log n/\log n)^2)\). See \cite{Brutman} and
\cite[Section~1.3]{Tao} for the history.

For triangular arrays, Erd\H{o}s and V\'ertesi \cite{ErdosVertesi}
proved that for every array there is a continuous function whose
interpolants diverge almost everywhere. Their estimate
\cite[Theorem~2.1]{ErdosVertesi1981} states that for every
\(\varepsilon>0\) there are \(\eta(\varepsilon)>0\) and sets \(H_n\)
of measure at most \(\varepsilon\) such that
\(\lambda_n(x)>\eta(\varepsilon)\log n\) for
\(x\in[-1,1]\setminus H_n\) and \(n\ge n_0(\varepsilon)\). In
particular,
\[
 \limsup_{n\to\infty}\frac{\lambda_n(x)}{\log n}>0
 \quad\text{for almost every }x.
\]
Theorem~\ref{thm:main}(ii) gives the sharp constant \(2/\pi\).

Erd\H{o}s derived the density of the set of points satisfying
\eqref{eq:erdos-limsup} from the estimate
\(\sup_{a<x<b}\lambda_n(x)>(2/\pi-\varepsilon)\log n\) for
\(n\ge n_0(\varepsilon,a,b)\), whose proof he described as complicated
and unpublished \cite[p.~68, equation~(6)]{Erdos}.
Tao \cite[Theorem~1.10(i)]{Tao} proved that every fixed nondegenerate
interval \(I\subset[-1,1]\) satisfies
\begin{equation}\label{eq:tao-interval}
 \sup_{x\in I}\lambda_n(x)\ge\frac2\pi\log n-O_I(1).
\end{equation}
Combined with Baire's theorem, this gives, for every prescribed
\(\omega(n)\to\infty\), a comeager set of points \(x\) for which
\[
 \lambda_n(x)\ge\frac2\pi\log n-\omega(n)
\]
for infinitely many \(n\) \cite[Corollary~1.11 and Remark~1.12]{Tao}.
Theorem~\ref{thm:main}(i) replaces \(\omega(n)\) by a constant
depending on the point, on a dense set of points.
Tao also expressed the tentative belief that the dependence on \(I\) of
the term \(O_I(1)\) in \eqref{eq:tao-interval} cannot be entirely
eliminated \cite[footnote to Remark~1.12]{Tao}. The array of
Theorem~\ref{thm:nonuniform} confirms this.

\begin{corollary}\label{cor:interval-constant}
For the array of Theorem~\ref{thm:nonuniform}, there is no finite
\(C\) such that
\[
 \sup_{x\in I}\lambda_n(x)\ge\frac2\pi\log n-C
 \qquad(n\ge n_0(I))
\]
for every nondegenerate compact interval \(I\subset(-1,1)\).
\end{corollary}

\subsection{Outline of the proofs}

The two parts of Theorem~\ref{thm:main} are proved independently.

Part~(ii) is proved in Sections~\ref{sec:cauchy} and~\ref{sec:ae}.
Let \(\nu_k\) be proportional to \(1/|P_n'(x_{k,n})|\) with total mass
one, and let \(\sigma_k\) be the sign of \(P_n'(x_{k,n})\). The
functions \(m(z)=\sum_k\nu_k/(z-x_{k,n})\) and
\(g(z)=\sum_k\sigma_k\nu_k/(z-x_{k,n})\) satisfy
\(\lambda_n(x)|g(x)|=\sum_k\nu_k/|x-x_{k,n}|\), and \(m\pm g\) are
Cauchy transforms of probability measures. At height \(n^{-a}\) above
the real axis, with \(0<a<1\), the function \(g\) is negligible
compared with \(\Im m\). A harmonic measure identity for \(m\pm g\)
then shows that \(|g(y)|\) is at most a constant multiple of
\(|\Im m(x+in^{-a})|\) on a set of real points \(y\) near \(x\) whose
harmonic measure, seen from \(x+in^{-a}\), is bounded below. On a set of positive measure where
\(\lambda_n\le c\log n\) for all large \(n\), with \(c<2/\pi\),
this leads to an inequality between Poisson integrals that fails as
\(n\to\infty\).

Part~(i) is proved in Sections~\ref{sec:local}--\ref{sec:dense}. If it
fails on an interval, Baire's theorem gives a subinterval \(I\) on
which \(\lambda_n\le(2/\pi)\log n+C\) for all \(n\). Under this bound
the local estimates of Tao \cite[Theorem~4.1(ii)]{Tao} hold on \(I\).
A local form of M.~Riesz's interpolation formula then shows that the
derivative of each polynomial piece \(q\) of \(\lambda_n\) is at
most \(\pi n\rho_n(x)((2/\pi)\log n+O(1))\), where \(\rho_n\) is the
local density of the nodes, and that
\(|q'(x)|\ge\pi n\rho_n(x)((2/\pi)\log n-O(1))\) forces
\(\lambda_n\ge(2/\pi)\log n-O(1)\) at a point within \(O(1/n)\) of
\(x\) (Section~\ref{sec:local}). The jump
of \(\lambda_n'\) at a node is an explicit sum over the other nodes,
and positive definiteness of the kernel \((t^2+n^{-2})^{-1/2}\) shows
that a weighted average of the jumps is at least
\(2\pi n\rho_n((2/\pi)\log n-O(1))\) (Section~\ref{sec:energy}). Hence
a positive proportion of the nodes in \(I\) have a jump of this size.
This gives sets \(A_n\subset I\) of measure comparable to \(1/\log n\)
on which \(\lambda_n>(2/\pi)\log n-O(1)\), and a second-moment
estimate along \(n=2^j\) shows that a set of positive measure lies in
infinitely many of them (Section~\ref{sec:dense}).

Theorem~\ref{thm:nonuniform} is proved in
Sections~\ref{sec:weight}--\ref{sec:array}. The nodes are the zeros of
the Bernstein--Szeg\H{o} polynomials \(\sum_rh_rT_{n-r}\), where
\(T_k\) is the Chebyshev polynomial and \(h(z)=\sum_rh_rz^r\) has no
zero in the closed unit disk. For these nodes, on compact subsets of
\((-1,1)\),
\[
 \lambda_n(x)\le\frac2\pi\log n+3-\frac{Lv(x)}{\pi v(x)},
 \qquad
 Lv(x)=\int_{-1}^1\frac{v(x)-v(y)}{|x-y|}\,dy,
\]
where \(v(\cos\theta)=|h(e^{i\theta})|^{-1}\)
(Section~\ref{sec:nodes}). Section~\ref{sec:weight} constructs smooth
positive functions \(v_j\) for which \(Lv_j/v_j\) is eventually large
at every point of \([-1,1]\). They approximate a continuous function
which vanishes exactly on a nowhere dense compact set \(F\) with
\(\int_{[-1,1]\setminus F}|x-y|^{-1}\,dy=\infty\) for every \(x\in F\).

\subsection{Notation}

All logarithms are natural, and \(|E|\) denotes the Lebesgue measure of
\(E\). We write \(c_0=2/\pi\). The index \(n\) is omitted when a single
row is discussed. The notation \(J\Subset U\) means that \(J\) is a
compact subset of the open set \(U\). In
Sections~\ref{sec:local}--\ref{sec:dense}, implied constants may depend
on the fixed intervals, on the constants \(C\) and \(D\), and on the
function \(f\) of Lemma~\ref{lem:energy}, but not on \(n\), on the
point \(x\), or on the
coefficients \(a_k\) of the polynomials \(q\) in
Lemma~\ref{lem:local}.

\section{Cauchy transforms of positive measures}\label{sec:cauchy}

Fix a row with \(n\ge2\), omit the index \(n\), and put
\[
 S=\sum_k\frac1{|P'(x_k)|},\qquad
 \nu_k=\frac1{S|P'(x_k)|},\qquad
 \sigma_k=\operatorname{sgn}P'(x_k).
\]
Define
\begin{equation}\label{eq:transforms}
 m(z)=\sum_k\frac{\nu_k}{z-x_k},\qquad
 g(z)=\sum_k\frac{\sigma_k\nu_k}{z-x_k}
     =\frac1{SP(z)}.
\end{equation}
The last identity is the partial fraction expansion of \(1/P\).
Expanding it at infinity gives
\begin{equation}\label{eq:moments}
 \sum_k\sigma_k\nu_kx_k^j=0\qquad(0\le j\le n-2).
\end{equation}
The measures with masses \((1\pm\sigma_k)\nu_k\) at the points \(x_k\)
are therefore probability measures, and \(m\pm g\) are their Cauchy
transforms.

For real \(x\) different from the nodes, and for \(s>0\), write
\[
 H(x)=\sum_k\frac{\nu_k}{|x-x_k|},\qquad
 \gamma_s(x)=-\Im m(x+is),\qquad
 p_s(t)=\frac{s}{\pi(t^2+s^2)}.
\]
Then
\begin{equation}\label{eq:lebesgue-transform}
 \lambda_n(x)=\frac{H(x)}{|g(x)|},\qquad
 H(x)=\frac2\pi\int_0^\infty\gamma_s(x)\,\frac{ds}{s},
\end{equation}
and the semigroup property of the Poisson kernel gives
\begin{equation}\label{eq:semigroup}
 \gamma_s=p_{s-h}*\gamma_h\qquad(s>h>0).
\end{equation}

\begin{lemma}\label{lem:cancellation}
For every row with \(n\ge2\), every \(0<h\le1\), and every
\(x\in[-1,1]\),
\begin{equation}\label{eq:cancellation-bound}
 \frac{|g(x+ih)|}{\gamma_h(x)}
 \le\frac{4+h^2}{h^2\sinh((n-1)h/2)}.
\end{equation}
Consequently, if \(0<a<1\) and \(h=n^{-a}\), then
\begin{equation}\label{eq:cancellation}
 \sup_{x\in[-1,1]}\frac{|g(x+ih)|}{\gamma_h(x)}\longrightarrow0
 \qquad(n\to\infty),
\end{equation}
uniformly over all rows with \(n\) nodes.
\end{lemma}

\begin{proof}
Set \(z=x+ih\) and \(p=T_{n-1}\), the Chebyshev polynomial of the
first kind. The polynomial \((p(t)-p(z))/(t-z)\) has degree at most
\(n-2\) in \(t\), so \eqref{eq:moments} gives
\[
 p(z)g(z)=\sum_k\frac{\sigma_k\nu_kp(x_k)}{z-x_k},
 \qquad |p(z)g(z)|\le\frac1h,
\]
using \(|p(x_k)|\le1\) and \(\sum_k\nu_k=1\).
Write \(z=\cos(u+iv)\), with \(u,v\in\R\). Then
\(h\le\sinh|v|\), so \(|v|\ge\operatorname{arsinh}h\ge h/2\).
The identity \(T_{n-1}(\cos w)=\cos((n-1)w)\) yields
\[
 |p(z)|^2=\cos^2((n-1)u)+\sinh^2((n-1)v)
 \ge\sinh^2((n-1)h/2).
\]
Finally, since the nodes and \(x\) lie in \([-1,1]\),
\[
 \gamma_h(x)=\sum_k\frac{\nu_kh}{(x-x_k)^2+h^2}
 \ge\frac{h}{4+h^2}.
\]
Combining these bounds proves \eqref{eq:cancellation-bound}.
For \(h=n^{-a}\), the right-hand side of \eqref{eq:cancellation-bound}
tends to zero, since the hyperbolic sine grows exponentially in
\(n^{1-a}\), while \(h^{-2}\) grows polynomially. This proves
\eqref{eq:cancellation}.
\end{proof}

\begin{lemma}\label{lem:boundary}
Let \(F\) be the Cauchy transform of a probability measure with finite
support in \(\R\). For every bounded real interval \(S_0\), every
\(x\in\R\), and every \(h>0\),
\begin{equation}\label{eq:harmonic-measure}
 \int_{\R}p_h(x-y)\,
            \mathbf1_{\{F(y)\in S_0\}}\,dy
 =\frac1\pi\int_{S_0}
       \frac{-\Im F(x+ih)}{(t-\Re F(x+ih))^2+(\Im F(x+ih))^2}\,dt.
\end{equation}
\end{lemma}

\begin{proof}
For \(\Im w<0\), define
\[
 B(w)=\frac1\pi\int_{S_0}
       \frac{-\Im w}{(t-\Re w)^2+(\Im w)^2}\,dt.
\]
The function \(B\) is harmonic and takes values between zero and one.
Since \(F\) maps the upper half-plane into the lower half-plane,
\(B\circ F\) is bounded and harmonic in the upper half-plane. At every
real point \(y\) which is neither a pole of \(F\) nor a preimage of an
endpoint of \(S_0\), its boundary value is
\(\mathbf1_{\{F(y)\in S_0\}}\). The excluded points form a finite set,
because \(F\) is a nonconstant rational function. The Poisson
representation of the bounded harmonic function \(B\circ F\) now gives
\eqref{eq:harmonic-measure}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}(ii)}\label{sec:ae}

The set of points \(x\in(-1,1)\) at which \eqref{eq:main-ae} fails is
the union, over rational \(0<c<c_0\) and integers \(N\ge2\), of the
measurable sets
\[
 \{y\in(-1,1):\lambda_n(y)\le c\log n\text{ for every }n\ge N\}.
\]
If Theorem~\ref{thm:main}(ii) fails, one of these sets, which we call
\(E\), has positive measure. For the corresponding \(c\) and \(N\),
\begin{equation}\label{eq:low-set}
 \lambda_n(y)\le c\log n\qquad(y\in E,\ n\ge N).
\end{equation}
Choose constants
\[
 K>1,\qquad 0<b<a<1,\qquad \frac{2b}{\pi cK}>1,
\]
which is possible because \(c<2/\pi\). Set
\[
 h=n^{-a},\qquad\eta=n^{-b},\qquad
 H^\eta(x)=\frac2\pi\int_\eta^1\gamma_s(x)\,\frac{ds}{s}.
\]
By \eqref{eq:lebesgue-transform}, \(H^\eta\le H\). For \(s>0\)
and real \(x,y,t\), the triangle inequality gives
\[
 |y+is-t|\le |x+is-t|+|x-y|
 \le\left(1+\frac{|x-y|}{s}\right)|x+is-t|.
\]
Taking reciprocal squares and summing against the masses \(\nu_k\)
yields \(\gamma_s(x)\le(1+|x-y|/s)^2\gamma_s(y)\). Integrating over
\(\eta\le s\le1\), we obtain
\begin{equation}\label{eq:potential-comparison}
 H^\eta(x)\le\left(1+\frac{|x-y|}{\eta}\right)^2H^\eta(y).
\end{equation}

Fix \(x\in E\), and write
\[
 u=\Re m(x+ih),\qquad\gamma=\gamma_h(x),\qquad
 S_x=[u-K\gamma,u+K\gamma].
\]
With respect to the probability measure \(p_h(x-y)\,dy\), each of the
two sets
\[
 \{y:m(y)+g(y)\in S_x\},\qquad\{y:m(y)-g(y)\in S_x\}
\]
has measure
\[
 p_K+o(1),\qquad p_K=\frac2\pi\arctan K>\frac12,
\]
where the error is uniform in \(x\in E\). Indeed, for \(F=m\pm g\),
\eqref{eq:cancellation} gives
\(\Re F(x+ih)=u+o(\gamma)\) and
\(-\Im F(x+ih)=\gamma(1+o(1))\), and substituting \(t=u+\gamma s\)
in \eqref{eq:harmonic-measure} gives
\(\pi^{-1}\int_{-K}^K(1+s^2)^{-1}\,ds+o(1)=p_K+o(1)\).
The intersection of the two sets therefore has measure at least
\begin{equation}\label{eq:event-intersection}
 q_K+o(1),\qquad q_K=2p_K-1>0.
\end{equation}
Choose \(R\) so that \(\int_{|t|>Rh}p_h(t)\,dt<q_K/8\); by scaling,
\(R\) does not depend on \(h\). Let
\[
 E_n=\{x\in E:(p_h*\mathbf1_{\R\setminus E})(x)<q_K/8\}.
\]
Since \(p_h*\mathbf1_{\R\setminus E}\to0\) almost everywhere on \(E\)
as \(h\to0\), we have \(|E\setminus E_n|\to0\). For all sufficiently
large \(n\), the quantity in \eqref{eq:event-intersection} is greater
than \(q_K/2\). For \(x\in E_n\), the sets
\(\R\setminus E\) and \(\{y:|y-x|>Rh\}\) have total measure less than
\(q_K/4\) with respect to \(p_h(x-y)\,dy\). Hence there is a point
\(y\in E\), different from the nodes, with \(|y-x|\le Rh\) and
\(m(y)\pm g(y)\in S_x\). Since \(S_x\) has length \(2K\gamma_h(x)\),
\[
 |g(y)|\le K\gamma_h(x).
\]
Equations \eqref{eq:lebesgue-transform} and \eqref{eq:low-set} give
\[
 H^\eta(y)\le H(y)=\lambda_n(y)|g(y)|
 \le cK(\log n)\gamma_h(x).
\]
Together with \eqref{eq:potential-comparison}, this yields
\begin{equation}\label{eq:local-comparison}
 H^\eta(x)\le(1+Rh/\eta)^2H^\eta(y)
 \le cK(1+Rh/\eta)^2(\log n)\gamma_h(x)
 \qquad(x\in E_n).
\end{equation}

Let \(\mathcal K_n\) be convolution with the even probability density
\[
 k_n(t)=\frac1{b\log n}\int_\eta^1p_{s-h}(t)\,\frac{ds}{s};
\]
its integral is one because \(\int_\eta^1ds/s=b\log n\).
Equation \eqref{eq:semigroup} shows that
\[
 H^\eta=\frac{2b}{\pi}(\log n)\,\mathcal K_n\gamma_h.
\]
Thus \eqref{eq:local-comparison} becomes
\begin{equation}\label{eq:kernel-ratio}
 \frac{\mathcal K_n\gamma_h(x)}{\gamma_h(x)}\le\frac1{A_n}
 \quad(x\in E_n),\qquad
 A_n=\frac{2b}{\pi cK}(1+Rh/\eta)^{-2}\longrightarrow A
 =\frac{2b}{\pi cK}>1.
\end{equation}
Integrate \eqref{eq:kernel-ratio} over \(E_n\), restrict the
convolution to \(y\in E_n\), and average the resulting double integral
with the one obtained by exchanging \(x\) and \(y\). Since
\(\gamma_h>0\), \(k_n\) is even, and \((r+r^{-1})/2\ge1\) for \(r>0\),
\begin{equation}\label{eq:symmetrized}
 \frac{|E_n|}{A_n}
 \ge\iint_{E_n\times E_n}k_n(x-y)
                  \frac{\gamma_h(y)}{\gamma_h(x)}\,dy\,dx
 \ge\iint_{E_n\times E_n}k_n(x-y)\,dy\,dx.
\end{equation}
The kernels \(k_n\) form an approximate identity: for every fixed
\(\delta>0\),
\[
 \int_{|t|>\delta}k_n(t)\,dt
 \le\frac{C}{b\log n}\int_\eta^1\min(1,s/\delta)\,\frac{ds}{s}
 \longrightarrow0.
\]
It follows that
\[
 \iint_{E\times E}k_n(x-y)\,dy\,dx\longrightarrow|E|.
\]
Replacing \(E\) by \(E_n\) changes this integral by at most
\(2|E\setminus E_n|\). Letting \(n\to\infty\) in
\eqref{eq:symmetrized} therefore yields
\[
 \frac{|E|}{A}\ge|E|,
\]
contrary to \(|E|>0\) and \(A>1\). This proves
Theorem~\ref{thm:main}(ii).

\begin{proof}[Proof of Corollary~\ref{cor:positive-measure}]
Otherwise there are an array, a set \(E\), a constant \(c<2/\pi\), and
an infinite set \(\mathcal N\) of integers such that
\(\lambda_n(y)\le c\log n\) for every \(y\in E\) and every
\(n\in\mathcal N\). The argument above, with \(n\) restricted to
\(\mathcal N\), gives the same contradiction \(|E|/A\ge|E|\) with
\(A>1\).
\end{proof}

\section{A local form of Riesz's interpolation formula}
\label{sec:local}

M.~Riesz's interpolation formula \cite{Riesz} expresses the derivative
of a trigonometric polynomial through its values at equally spaced
points. Its analogue for entire functions \(F\) of exponential type one
which are bounded on the real axis reads
\(F'(0)=\sum_j(-1)^jF(t_j)/t_j^2\), with \(t_j=(j+\tfrac12)\pi\).
We use the following version on a disk.

\begin{lemma}\label{lem:riesz}
Suppose that \(T\ge2\pi\) and that \(F\) is holomorphic in a
neighborhood of the disk \(\{|z|\le T\}\), is real on the real axis,
and satisfies
\[
 |F(u+iv)|\le e^{|v|}
\]
throughout this disk. Then
\begin{equation}\label{eq:riesz-derivative}
 |F'(0)|\le 1+O(T^{-1}).
\end{equation}
If \(F'(0)\ge 1-\delta\), where \(\delta\ge0\), then
\begin{equation}\label{eq:riesz-stability}
 F(\pi/2)\ge 1-\frac{\pi^2}{4}\delta-O(T^{-1}).
\end{equation}
The implied constants are absolute.
\end{lemma}

\begin{proof}
Choose \(R=m\pi\), with \(m\) an integer, such that \(T/2\le R<T\),
and integrate
\[
 \frac{F(z)}{z^2\cos z}
\]
around \(|z|=R\). On this circle, \(e^{|\Im z|}\le8|\cos z|\).
Indeed, write \(z=u+iv\). For \(|v|\ge1\), use
\(|\cos(u+iv)|\ge\sinh|v|\ge e^{|v|}/4\).
For \(|v|\le1\), put \(d=R-|u|=v^2/(R+|u|)\le1/2\); then
\(|\cos z|\ge|\cos u|=|\cos d|\ge1/2\), while \(e^{|v|}\le e<3\).
The contour integral, divided by \(2\pi i\), therefore has absolute
value at most \(8/R\). Computing the residues at zero and at the
points \(t_j=(j+\tfrac12)\pi\) gives
\begin{equation}\label{eq:riesz-formula}
 F'(0)=\sum_{|t_j|<R}\frac{(-1)^jF(t_j)}{t_j^2}+O(T^{-1}).
\end{equation}
Applying the same formula to the function \(\sin z\) gives
\[
 \sum_{|t_j|<R}\frac1{t_j^2}=1+O(T^{-1}).
\]
Together with \(|F(t_j)|\le1\), this proves
\eqref{eq:riesz-derivative}. Separating the term with \(t_0=\pi/2\)
in \eqref{eq:riesz-formula} gives
\[
 1-\delta\le \frac4{\pi^2}F(\pi/2)+1-\frac4{\pi^2}+O(T^{-1}),
\]
which proves \eqref{eq:riesz-stability}.
\end{proof}

Let
\[
 S_n=\sum_k\frac1{|P_n'(x_{k,n})|},\qquad
 \alpha_n=\frac1n\log S_n,\qquad
 U_n(z)=\frac1n\log\frac1{|P_n(z)|}.
\]
The following proposition is \cite[Theorem~4.1(ii)]{Tao}, with the
hypothesis \(\sup_I\lambda_n\ll n^{O(1)}\) of that theorem specialized
to \(\sup_I\lambda_n\le n\). The quantity \(\alpha_n\) and the
function \(\rho_n\) defined in the proposition are those of
\cite[equations~(4.11) and~(4.15)]{Tao}, and the two conclusions are
\cite[equations~(4.6) and~(4.7)]{Tao}.

\begin{proposition}\label{prop:tao}
Let \(I\Subset(-1,1)\) be a fixed nondegenerate closed interval, and
suppose that \(\sup_I\lambda_n\le n\) for all sufficiently large \(n\).
Define
\[
 \rho_n(x)=-\frac1{\pi^2}\int_{\R\setminus I}
                  \frac{U_n(y)-\alpha_n}{(y-x)^2}\,dy.
\]
For each fixed compact interval \(I'\Subset\operatorname{int}I\), the
following hold uniformly for all sufficiently large \(n\).
\begin{enumerate}
\item[(i)] The functions \(\rho_n\) are bounded above and below by
positive constants on \(I'\), and are uniformly Lipschitz there:
\[
 \rho_n(x)\asymp_{I'}1,\qquad
 |\rho_n(x)-\rho_n(x_0)|\ll_{I'}|x-x_0|
 \qquad(x,x_0\in I').
\]
\item[(ii)] For \(x\in I'\) and \(\eta\ge\log n/n\),
\begin{equation}\label{eq:potential}
 U_n(x+i\eta)=\alpha_n-\pi\eta\rho_n(x)
              +O_{I'}\!\left(\frac{\log n}{n}+\eta^3\right).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{lemma}\label{lem:quadrature}
Under the hypotheses of Proposition~\ref{prop:tao}, fix a compact
interval \(I'\Subset\operatorname{int}I\).
For Lipschitz functions \(\varphi_n\) on \(\R\) supported in \(I'\),
with uniformly bounded supremum norms and Lipschitz constants,
\begin{equation}\label{eq:quadrature}
 \frac1n\sum_k \varphi_n(x_{k,n})
 =\int \varphi_n(x)\rho_n(x)\,dx+O(n^{-1/4}).
\end{equation}
\end{lemma}

\begin{proof}
Let \(\mu_n=n^{-1}\sum_k\delta_{x_{k,n}}\) and
\(Q_h=h^{-1}\int_h^{2h}p_t\,dt\), where
\(p_t(y)=t/(\pi(y^2+t^2))\). The function \(Q_h\) is an even
probability density with
\(\int_{|y|>\sqrt h}Q_h(y)\,dy=O(\sqrt h)\), so
\(\|Q_h*\varphi_n-\varphi_n\|_\infty=O(\sqrt h)\).
Since \(-\partial_tU_n(x+it)=\pi(p_t*\mu_n)(x)\), equation
\eqref{eq:potential} gives, for \(h\ge\log n/n\),
\[
 (Q_h*\mu_n)(x)=\frac{U_n(x+ih)-U_n(x+2ih)}{\pi h}
 =\rho_n(x)+O\!\left(\frac{\log n}{nh}+h^2\right)
 \qquad(x\in I').
\]
Integrating against \(\varphi_n\) and using Fubini's theorem gives
\eqref{eq:quadrature} with an error
\(O(\sqrt h+\log n/(nh)+h^2)\). Taking \(h=n^{-1/2}\) proves the
lemma.
\end{proof}

\begin{lemma}\label{lem:local}
Let \(I\Subset(-1,1)\) be a fixed nondegenerate closed interval. Suppose that,
for all sufficiently large \(n\),
\begin{equation}\label{eq:local-upper}
 \lambda_n(x)\le \Lambda_n:=c_0\log n+C\qquad(x\in I),
\end{equation}
where \(C\) is fixed. Then the hypothesis of
Proposition~\ref{prop:tao} holds; let \(\rho_n\) be as in that
proposition. For every fixed interval
\(J\Subset\operatorname{int}I\) and every real polynomial
\[
 q(x)=\sum_{k=1}^n a_k\ell_{k,n}(x),\qquad |a_k|\le1,
\]
we have, uniformly for \(x\in J\),
\begin{equation}\label{eq:derivative-bounds}
 |q'(x)|\le \pi n\rho_n(x)(\Lambda_n+o(1)),\qquad
 |q''(x)|\le C_Jn^2\log n.
\end{equation}
Moreover, for every fixed \(D\), if \(x\in J\) and
\begin{equation}\label{eq:large-derivative}
 \frac{|q'(x)|}{\pi n\rho_n(x)}\ge c_0\log n-D,
\end{equation}
then there is \(y=x+O_J(n^{-1})\) such that
\begin{equation}\label{eq:nearby-point}
 \lambda_n(y)\ge c_0\log n-D',
\end{equation}
where \(D'\) depends on \(I,J,C,D\), but not on \(n,x,q\).
\end{lemma}

\begin{proof}
Fix \(I'\Subset\operatorname{int}I\) with \(J\Subset\operatorname{int}I'\).
For \(\Re z\in I'\) and \(\Im z=\eta\ge\log n/n\), the formula for
\(\ell_{k,n}\) and \eqref{eq:potential} give
\begin{equation}\label{eq:complex-interpolant}
 |q(z)|\le\frac{S_n|P_n(z)|}{\eta}
 \le\frac1\eta\exp\!\left(\pi n\eta\rho_n(\Re z)
                              +O(\log n+n\eta^3)\right).
\end{equation}
Fix \(x\in J\), and put
\[
 L=n^{-1/5},\qquad H=n^{-2/5},\qquad
 \omega=\pi n\rho_n(x)(1+n^{-1/10}).
\]
Consider the rectangle
\(\{z:|\Re z-x|\le L,\ 0\le\Im z\le H\}\).
On its upper side, \(|q(z)|\le\Lambda_n e^{\omega H}\). Indeed,
\(\omega H\) exceeds \(\pi nH\rho_n(x)\) by
\(\pi\rho_n(x)n^{1/2}\), which dominates the term \(O(n^{2/5})\)
coming from the Lipschitz bound for \(\rho_n\) and the remaining terms
\(O(\log n)\) in \eqref{eq:complex-interpolant}.
On its lower side, \(|q|\le\lambda_n\le\Lambda_n\). On its vertical
sides, the Bernstein--Walsh inequality gives
\(|q|\le\Lambda_n\exp(O_I(n))\).
Put \(f(z)=\Lambda_n^{-1}q(z)e^{i\omega(z-x)}\). Then \(|f|\le1\) on
the horizontal sides and \(|f|\le e^B\) on the vertical sides, with
\(B=O_I(n)\). Set
\[
 \Psi(z)=2B\left[e^{(z-x-L)/H}+e^{(-z+x-L)/H}\right].
\]
The real part of \(\Psi\) is nonnegative on the rectangle, and it is
at least \(B\) on the vertical sides, since \(\cos(v/H)\ge1/2\) for
\(0\le v\le H\). The maximum principle gives
\(|f(z)e^{-\Psi(z)}|\le1\) in the rectangle.
At distance at least \(L/2\) from the vertical sides,
\(|e^{\Psi(z)}|\le\exp(O(n e^{-L/(2H)}))=1+O(n^{-10})\). Since \(q\) is
real on the real axis, reflection gives, for all sufficiently large
\(n\),
\begin{equation}\label{eq:local-growth}
 |q(x+u+iv)|\le\Lambda_n(1+n^{-10})e^{\omega|v|}
 \qquad(|u|\le L/2,\ |v|\le H).
\end{equation}
The function
\[
 F(t)=\frac{q(x+t/\omega)}{\Lambda_n(1+n^{-10})}
\]
satisfies the hypotheses of Lemma~\ref{lem:riesz} on a disk of radius
\(T\asymp_J n^{3/5}\).
By \eqref{eq:riesz-derivative},
\[
 |q'(x)|=\omega\Lambda_n(1+n^{-10})|F'(0)|
 \le\pi n\rho_n(x)\Lambda_n(1+n^{-1/10})
                       (1+O(n^{-3/5})).
\]
Since \(\Lambda_n n^{-1/10}=o(1)\), this gives the first bound in
\eqref{eq:derivative-bounds}. Cauchy's estimate on a disk of radius
comparable to \(n^{-1}\), together with \eqref{eq:local-growth}, gives
the second.

Now assume \eqref{eq:large-derivative}, and replace \(q\) by \(-q\) if
necessary, so that \(q'(x)>0\). For sufficiently large \(n\),
\[
 F'(0)\ge\frac{c_0\log n-D}
                 {\Lambda_n(1+n^{-1/10})(1+n^{-10})}
 \ge1-\frac{C_1}{\Lambda_n},\qquad C_1=1+\max\{C+D,0\}.
\]
Equation \eqref{eq:riesz-stability} then gives
\(q(x+\pi/(2\omega))\ge\Lambda_n-C_*\), with \(C_*\) depending only on
\(I,J,C,D\).
Since \(|q(y)|\le\lambda_n(y)\) for real \(y\), and
\(\omega\asymp_J n\), the point \(y=x+\pi/(2\omega)\) satisfies
\eqref{eq:nearby-point}.
\end{proof}

\section{Jumps of the derivative of the Lebesgue function}
\label{sec:energy}

The function \(\lambda_n\) is a polynomial on each of the intervals
into which the nodes divide the real line. At each node, write
\[
 \Delta_k=\lambda_n'(x_{k,n}+)-\lambda_n'(x_{k,n}-),\qquad
 \nu_k=\frac1{S_n|P_n'(x_{k,n})|}.
\]
For \(j\ne k\), the polynomial \(\ell_{j,n}\) has a simple zero at
\(x_{k,n}\), so the one-sided derivatives of \(|\ell_{j,n}|\) at
\(x_{k,n}\) differ by \(2|\ell_{j,n}'(x_{k,n})|\); the polynomial
\(\ell_{k,n}\) is positive near \(x_{k,n}\).
Since \(\ell_{j,n}(x)=P_n(x)/((x-x_{j,n})P_n'(x_{j,n}))\) and
\(P_n(x_{k,n})=0\), we obtain
\begin{equation}\label{eq:jump}
 \Delta_k=2\sum_{j\ne k}|\ell_{j,n}'(x_{k,n})|
     =2\sum_{j\ne k}\frac{\nu_j}{\nu_k|x_{k,n}-x_{j,n}|}.
\end{equation}

\begin{lemma}\label{lem:energy}
Under the hypotheses of Lemma~\ref{lem:local}, let \(f\) be a
nonnegative smooth function, not identically zero, with compact support
in \(\operatorname{int}I\). Then
\begin{equation}\label{eq:jump-average}
 \sum_k\frac{f(x_{k,n})^2}{n\rho_n(x_{k,n})}\cdot
       \frac{\Delta_k}{2\pi n\rho_n(x_{k,n})}
 \ge c_0\log n\int f(x)^2\,dx-O(1).
\end{equation}
The sum is over the nodes in the support of \(f\).
\end{lemma}

\begin{proof}
Put \(a_k=f(x_{k,n})/\rho_n(x_{k,n})\) for the nodes in the support of
\(f\), and \(a_k=0\) for the other nodes. Define
\[
 \mu_n=\frac1n\sum_k a_k\delta_{x_{k,n}},\qquad
 K_\varepsilon(t)=\frac1{\sqrt{t^2+\varepsilon^2}}.
\]
The kernel \(K_\varepsilon\) is positive definite, since
\[
 K_\varepsilon(t)=\frac1{\sqrt\pi}
       \int_0^\infty s^{-1/2}e^{-s\varepsilon^2}e^{-st^2}\,ds
\]
is a superposition of Gaussians with positive weights. For finite
signed measures \(\sigma,\tau\) on \(\R\), write
\[
 \mathcal E_\varepsilon(\sigma,\tau)
 =\iint K_\varepsilon(x-y)\,d\sigma(x)\,d\tau(y).
\]
Since \(\mathcal E_\varepsilon(\mu_n-f\,dx,\mu_n-f\,dx)\ge0\),
\begin{equation}\label{eq:energy-positivity}
 \mathcal E_\varepsilon(\mu_n,\mu_n)
 \ge2\mathcal E_\varepsilon(\mu_n,f\,dx)
       -\mathcal E_\varepsilon(f\,dx,f\,dx).
\end{equation}
Take \(\varepsilon=1/n\). Subtracting \(f(x)\) in the integral over
\(|t|\le1\), and using the Lipschitz bound for \(f\), we obtain,
uniformly in \(x\),
\begin{equation}\label{eq:kernel-asymptotic}
 (K_{1/n}*f)(x)=2\log n\,f(x)+O_f(1).
\end{equation}
The total mass of \(\mu_n\) is bounded. By
Lemma~\ref{lem:quadrature}, applied to \(\varphi_n=f^2/\rho_n\),
\begin{equation}\label{eq:weighted-quadrature}
 \int f\,d\mu_n
 =\frac1n\sum_k\frac{f(x_{k,n})^2}{\rho_n(x_{k,n})}
 =\int f^2\,dx+O(n^{-1/4}).
\end{equation}
By \eqref{eq:kernel-asymptotic} again,
\[
 \mathcal E_{1/n}(f\,dx,f\,dx)=2\log n\int f^2\,dx+O(1).
\]
Together with
\eqref{eq:energy-positivity}--\eqref{eq:weighted-quadrature}, this
yields
\begin{equation}\label{eq:energy-lower}
 \mathcal E_{1/n}(\mu_n,\mu_n)
 \ge2\log n\int f^2\,dx-O(1).
\end{equation}
The diagonal terms contribute \(n^{-1}\sum_k a_k^2=O(1)\) to
\(\mathcal E_{1/n}(\mu_n,\mu_n)\). Since
\(K_{1/n}(t)\le1/|t|\) for \(t\ne0\),
\begin{equation}\label{eq:off-diagonal}
 \frac1{n^2}\sum_{k\ne j}\frac{a_ka_j}{|x_{k,n}-x_{j,n}|}
 \ge2\log n\int f^2\,dx-O(1).
\end{equation}
By \eqref{eq:jump}, the left side of \eqref{eq:jump-average} equals
\[
 \frac1{\pi n^2}\sum_{k\ne j}
       \frac{a_k^2\nu_j}{\nu_k|x_{k,n}-x_{j,n}|}.
\]
Adding the terms with indices \((k,j)\) and \((j,k)\), and using
\[
 a_k^2\frac{\nu_j}{\nu_k}+a_j^2\frac{\nu_k}{\nu_j}
 \ge2a_ka_j,
\]
we see from \eqref{eq:off-diagonal} that this expression is at least
\[
 \frac1{\pi n^2}\sum_{k\ne j}
       \frac{a_ka_j}{|x_{k,n}-x_{j,n}|}
 \ge\frac2\pi\log n\int f^2\,dx-O(1).
\]
This proves \eqref{eq:jump-average}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}(i)}\label{sec:dense}

\begin{proposition}\label{prop:positive-measure}
Assume the upper bound \eqref{eq:local-upper} on a fixed nondegenerate
closed interval \(I\Subset(-1,1)\). There are a constant \(D_*\)
and a measurable set \(G\subset\operatorname{int}I\), with \(|G|>0\),
such that every \(x\in G\) satisfies
\[
 \lambda_n(x)>c_0\log n-D_*
\]
for infinitely many \(n\).
\end{proposition}

\begin{proof}
Choose compact intervals \(J_0\Subset\operatorname{int}J_1\) and
\(J_1\Subset\operatorname{int}I\), and
choose \(f\) as in Lemma~\ref{lem:energy} with \(\supp f\subset J_0\).
All constants below are independent of \(n\). Let
\[
 w_k=\frac{f(x_{k,n})^2}{n\rho_n(x_{k,n})},\qquad
 \widehat\Delta_k=\frac{\Delta_k}{2\pi n\rho_n(x_{k,n})},\qquad W=\int f^2\,dx>0.
\]
By Lemma~\ref{lem:quadrature},
\begin{equation}\label{eq:weights}
 \sum_kw_k=W+O(n^{-1/4}),\qquad 0\le w_k\le C_f/n.
\end{equation}
On each of the intervals into which the nodes divide the real line,
\(\lambda_n\) coincides with a polynomial \(\sum_ka_k\ell_{k,n}\) with
coefficients \(a_k\in\{-1,1\}\). Both one-sided derivatives of \(\lambda_n\) at a
node therefore satisfy \eqref{eq:derivative-bounds}, so
\begin{equation}\label{eq:jump-upper}
 0\le\widehat\Delta_k\le\Lambda_n+o(1)
\end{equation}
uniformly for the nodes in the support of \(f\).
Lemma~\ref{lem:energy}, \eqref{eq:weights}, and \eqref{eq:jump-upper}
show that
\begin{equation}\label{eq:weighted-sum}
 \sum_kw_k(\Lambda_n+1-\widehat\Delta_k)=O(1),
\end{equation}
and all terms of this sum are nonnegative for sufficiently large
\(n\). At a node with \(\widehat\Delta_k<c_0\log n-D\), the factor
\(\Lambda_n+1-\widehat\Delta_k\) in \eqref{eq:weighted-sum} is greater
than \(C+1+D\). Hence, if \(D\) is chosen sufficiently large, such
nodes have total weight at most \(W/2\). By \eqref{eq:weights}, for all
sufficiently large \(n\) the nodes in the support of \(f\) satisfying
\begin{equation}\label{eq:large-jump}
 \widehat\Delta_k\ge c_0\log n-D
\end{equation}
have total weight at least \(W/4\). Since \(w_k\le C_f/n\), there are
at least \(\kappa n\) such nodes, with \(\kappa>0\) independent of
\(n\). This remains true, with a smaller \(\kappa\), if the first and
the last node of the row are excluded.

Let \(x_{k,n}\) be a node satisfying \eqref{eq:large-jump}, other than
the first and the last. On at least one of the two intervals between
\(x_{k,n}\) and its neighbors, \(\lambda_n\) coincides with a
polynomial \(q\) such that
\[
 |q'(x_{k,n})|\ge\pi n\rho_n(x_{k,n})(c_0\log n-D).
\]
Lemma~\ref{lem:local} gives a point
\begin{equation}\label{eq:large-values}
 y_k=x_{k,n}+O(n^{-1}),\qquad
\lambda_n(y_k)\ge c_0\log n-D_1.
\end{equation}
The polynomial \(q\) equals one at both endpoints of this interval,
because \(\lambda_n=1\) at the nodes. By Rolle's theorem and
\eqref{eq:derivative-bounds}, the interval has length at least \(d/n\)
for some fixed \(d>0\) if it is contained in \(J_1\). If it is not
contained in \(J_1\), its length is at least
\(\operatorname{dist}(J_0,\R\setminus J_1)>0\).

Consequently an interval of length less than \(d/n\) contains at most
two of these nodes, and every interval of length \(O(n^{-1})\)
contains a bounded number of them. By
\eqref{eq:large-values}, the same holds for the points \(y_k\), counted
with multiplicity. Hence one can select at least \(\kappa_1n\) of the
points \(y_k\), any two of them at distance at least \(d_1/n\), for
fixed \(\kappa_1,d_1>0\).

Applying \eqref{eq:derivative-bounds} to each of the polynomials with
which \(\lambda_n\) coincides between and outside the nodes, we see
that \(\lambda_n\) is Lipschitz with constant
\(C_In\log n\) on a fixed compact subinterval of
\(\operatorname{int}I\) containing a neighborhood of \(J_0\). Choose a
sufficiently small \(b>0\) and \(D_2>D_1+C_Ib\), and let \(A_n\) be the
union of the intervals of radius
\[
 r_n=\frac{b}{n\log n}
\]
centered at the selected points. For all sufficiently large \(n\),
these intervals are disjoint and
\begin{equation}\label{eq:An}
 \lambda_n(x)>c_0\log n-D_2\quad(x\in A_n),\qquad
 \frac{c}{\log n}\le |A_n|\le\frac{C_2}{\log n}.
\end{equation}
Since the centers of the intervals forming \(A_m\) are at mutual
distance at least \(d_1/m\), every interval \(B\) satisfies
\[
 |A_m\cap B|\le C_3\left(\frac{|B|}{\log m}
                              +\frac1{m\log m}\right).
\]
Summing this inequality over the at most \(n\) intervals forming
\(A_n\) gives, for \(m>n\),
\begin{equation}\label{eq:intersection}
 |A_n\cap A_m|
 \le C_3\left(\frac{|A_n|}{\log m}
                              +\frac{n}{m\log m}\right).
\end{equation}
Put \(B_j=A_{2^j}\). Equations \eqref{eq:An} and
\eqref{eq:intersection} give
\begin{equation}\label{eq:dyadic-intersection}
 |B_j|\asymp j^{-1},\qquad
 |B_j\cap B_k|\le C_4\left(\frac1{jk}+\frac{2^{j-k}}k\right)
 \quad(j<k).
\end{equation}
Fix \(j_0\). As \(N\to\infty\), the sum of the measures of the sets
\(B_j\), \(j_0\le j\le N\), is at least a positive constant times
\(\log N\), and by \eqref{eq:dyadic-intersection} the integral of the
square of the sum of their indicator functions is \(O((\log N)^2)\).
The Cauchy--Schwarz inequality, in the form of the Chung--Erd\H{o}s
inequality \cite{ChungErdos}, gives a positive lower bound,
independent of \(j_0\), for
\[
 \Bigl|\bigcup_{j\ge j_0}B_j\Bigr|.
\]
These unions decrease to \(\limsup_{j\to\infty}B_j\) as
\(j_0\to\infty\), so
\begin{equation}\label{eq:limsup-set}
 \bigl|\limsup_{j\to\infty}B_j\bigr|>0.
\end{equation}
By \eqref{eq:An}, the proposition holds with
\(G=\limsup_{j\to\infty}B_j\) and \(D_*=D_2\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(i)]
Fix a nondegenerate compact interval \(K_0\subset(-1,1)\), and suppose
that no point of \(K_0\) has the property in
Theorem~\ref{thm:main}(i). Then
\begin{equation}\label{eq:additive-failure}
 \lambda_n(x)-c_0\log n\longrightarrow-\infty
 \qquad\text{for every }x\in K_0.
\end{equation}
By \eqref{eq:additive-failure}, the closed sets
\[
 Z_M=\{x\in K_0:\lambda_n(x)\le c_0\log n+M
                   \text{ for every }n\ge2\},
 \qquad M=1,2,\ldots,
\]
cover \(K_0\). By Baire's theorem, one of them contains a nondegenerate
closed interval \(I\), and \eqref{eq:local-upper} holds on \(I\) with
\(C=M\). Proposition~\ref{prop:positive-measure} then contradicts
\eqref{eq:additive-failure}. Thus every such \(K_0\) contains a point
with the property in Theorem~\ref{thm:main}(i).
\end{proof}

\section{Positive functions \texorpdfstring{\(v\)}{v} with large
\texorpdfstring{\(Lv/v\)}{Lv/v}}
\label{sec:weight}

In Sections~\ref{sec:weight}--\ref{sec:array} we prove
Theorem~\ref{thm:nonuniform}. A function on \([-1,1]\) is called
smooth if it extends to a smooth function on a neighborhood of
\([-1,1]\). For a function \(v\) on \([-1,1]\), write
\[
 Lv(x)=\int_{-1}^1\frac{v(x)-v(y)}{|x-y|}\,dy.
\]
In particular,
\begin{equation}\label{eq:L-bound}
 \|Lv\|_\infty\le2\|v'\|_\infty\qquad(v\in C^1([-1,1])).
\end{equation}

\subsection{The compact set}\label{subsec:set}

Let \(\varrho>0\) be a sufficiently small parameter, to be fixed at the
end of Subsection~\ref{subsec:integral}, and put
\[
 \delta_k=\varrho\,2^{-k},\qquad
 m_k=\left\lceil e^{1/\delta_k}\right\rceil\qquad(k\ge1).
\]
Start from the interval \([-1,1]\). At stage \(k\), replace each
interval of the previous stage by \(m_k\) closed subintervals of equal
length, separated by \(m_k-1\) open gaps of equal length; the first and
the last subinterval contain the endpoints of the original interval,
and the gaps cover the proportion \(\delta_k\) of its length. The
lengths of the intervals and of the gaps of stage \(k\) are
\[
 \ell_k=\frac{(1-\delta_k)\ell_{k-1}}{m_k},\qquad
 b_k=\frac{\delta_k\ell_{k-1}}{m_k-1},\qquad \ell_0=2.
\]
Let \(F\) be the intersection over \(k\) of the unions of the
intervals of stage \(k\), and let \(U=[-1,1]\setminus F\); we call the
components of \(U\) gaps. The set \(F\) is compact, contains the points
\(\pm1\), and has empty interior. Also,
\[
 |U|\le2\sum_k\delta_k=2\varrho.
\]
We shall show that there is an absolute constant \(\kappa>0\),
independent of \(\varrho\), such that
\begin{equation}\label{eq:F-density}
 |F\cap(x-r,x+r)|\ge\kappa r
 \qquad(x\in F,\ 0<r\le1),
\end{equation}
and that
\begin{equation}\label{eq:U-divergence}
 \int_U\frac{dy}{|x-y|}=\infty\qquad(x\in F).
\end{equation}

To prove \eqref{eq:F-density}, let \(k\) be the smallest index with
\(\ell_k\le r/16\), and let \(J\) be the interval of stage \(k-1\)
containing \(x\). At least half of every interval of every stage
belongs to \(F\). If \(|J|\le r\), then \(J\subset[x-r,x+r]\) and
\(|J|>r/16\). Otherwise \(J\cap[x-r,x+r]\) is an interval of length
\(s\ge r\). Writing \(a=\ell_k\) and \(b=b_k\), we have \(b\le a\) and
\(b/(a+b)\le2\delta_k\). The intervals of stage \(k\) contained in
\(J\cap[x-r,x+r]\) therefore have total length at least
\[
 (1-2\delta_k)s-2(a+b)\ge r/2,
\]
and their intersections with \(F\) have total length at least \(r/4\).
This proves \eqref{eq:F-density}.

For \eqref{eq:U-divergence}, let \(x\in F\) and \(k\ge1\). The interval
of stage \(k-1\) containing \(x\) contains at least \((m_k-1)/2\) gaps
of stage \(k\) on one side of \(x\). Among the \(\lfloor m_k/8\rfloor\)
of them nearest to \(x\), the \(j\)-th has length at least
\(\delta_k\ell_{k-1}/m_k\) and lies within distance
\(4j\ell_{k-1}/m_k\) of \(x\). The gaps of stage \(k\) thus contribute
\[
 \gg\delta_k\sum_{j\le m_k/8}\frac1j
 \gg\delta_k\log m_k\ge1
\]
to the integral in \eqref{eq:U-divergence}. Gaps of different stages
are disjoint, so the integral diverges.

\subsection{The function \texorpdfstring{\(u\)}{u}}
\label{subsec:integral}

On each gap \((b,c)\), put
\[
 r(x)=\frac{(x-b)(c-x)}{c-b},
\]
and put \(r=0\) on \(F\). Then \(r\) is Lipschitz with constant one,
and
\[
 r(x)\le\operatorname{dist}(x,F)\le2r(x)\qquad(x\in U).
\]
Put \(B=e^8\) and \(\eta=\kappa/4\), and fix \(0<\alpha<\eta\).
Define
\begin{equation}\label{eq:u-def}
 \phi(t)=[\log(B/t)]^{-\alpha},\qquad
 u(x)=\phi(r(x))\quad(x\in U),\qquad u(x)=0\quad(x\in F).
\end{equation}
The function \(u\) is continuous on \([-1,1]\), smooth and positive in
every gap, and bounded by one. We show that there are constants
\(c,C,s_0>0\), independent of \(\varrho\), such that
\begin{equation}\label{eq:ratio-lower}
 \frac{Lu(x)}{u(x)}\ge c\log\frac1{r(x)}-C
 \qquad(x\in U,\ r(x)<s_0).
\end{equation}

Fix \(x\in U\), write \(s=r(x)\) and \(\Theta=\log(B/s)\), and set
\[
 M(t)=|[-1,1]\cap(x-t,x+t)|,\qquad
 M_U(t)=|U\cap(x-t,x+t)|.
\]
There is a point of \(F\) within distance \(2s\) of \(x\).
For \(4s\le t\le2\), the bound \eqref{eq:F-density} at this point,
with radius \(t/2\), shows that \(|F\cap(x-t,x+t)|\ge\kappa t/2\).
Since \(M(t)\le2t\),
\begin{equation}\label{eq:U-proportion}
 M_U(t)\le(1-\eta)M(t)\qquad(4s\le t\le2).
\end{equation}

We split \(Lu(x)\) into the integrals over \(|y-x|<4s\) and over
\(|y-x|\ge4s\); all integrals in \(y\) are over subsets of
\([-1,1]\). The first is \(O(\phi(s))\), provided that \(\Theta\)
is sufficiently large.
Indeed, for \(|y-x|<s/2\), the formula for \(\phi'\) and the
Lipschitz bound for \(r\) give
\(|u(x)-u(y)|\ll\phi(s)|x-y|/s\). For \(s/2\le|y-x|<4s\), use
\(r(y)\le5s\) and \(\phi(5s)\ll\phi(s)\).

In the second integral, put \(l_\pm=1\pm x\) and
\(h_\pm=\max\{\log(l_\pm/(4s)),0\}\). Then
\[
 \int_{|y-x|\ge4s}\frac{u(x)}{|x-y|}\,dy=\phi(s)(h_-+h_+).
\]
For \(|y-x|\ge4s\) we have \(r(y)\le s+|x-y|\le5|x-y|/4\), so
\[
 \int_{|y-x|\ge4s}\frac{u(y)}{|x-y|}\,dy
 \le\int_{4s}^2 w(t)\,dM_U(t),\qquad w(t)=\frac{\phi(5t/4)}t,
\]
and \(w\) is decreasing. Integration by parts and
\eqref{eq:U-proportion} give
\[
 \int_{4s}^2 w(t)\,dM_U(t)
 \le(1-\eta)\left[w(4s)M(4s)+
                       \int_{4s}^2 w(t)\,dM(t)\right].
\]
Here \(w(4s)M(4s)=O(\phi(s))\). Each of the two sides with
\(l_\pm>4s\) contributes to the last integral at most
\[
 \int_{4s}^{l_\pm}\frac{\phi(5t/4)}t\,dt
 =\int_0^{h_\pm}(\Theta-\log5-z)^{-\alpha}\,dz
 \le\frac{(\Theta-\log5)^{-\alpha}}{1-\alpha}\,h_\pm,
\]
where \(0<h_\pm<\Theta-\log5\), and the last inequality follows by
evaluating the integral.

Since \(\alpha<\eta\),
\[
 \frac{1-\eta}{1-\alpha}
 \left(\frac{\Theta}{\Theta-\log5}\right)^\alpha
 \longrightarrow\frac{1-\eta}{1-\alpha}<1
 \qquad(\Theta\to\infty).
\]
For all sufficiently large \(\Theta\), therefore,
\[
 \int_{|y-x|\ge4s}\frac{u(y)}{|x-y|}\,dy
 \le C\phi(s)+(1-c)\phi(s)(h_-+h_+)
\]
for some \(c>0\). Adding the integral over \(|y-x|<4s\), we obtain
\[
 \frac{Lu(x)}{u(x)}\ge c(h_-+h_+)-C
 \ge c\log\frac1s-C,
\]
after increasing \(C\), since at least one of \(l_-,l_+\) is at least
one. This proves \eqref{eq:ratio-lower}.

Let \(R>1\) be given. We now fix \(\varrho\) so small that
\(\varrho/2<s_0\) and \(c\log(2/\varrho)-C>R+2\).
Every gap has length at most \(2\varrho\), so \(r(x)\le\varrho/2\) for
every \(x\in U\). Consequently,
\begin{equation}\label{eq:ratio-R}
 \frac{Lu(x)}{u(x)}>R+2\qquad(x\in U).
\end{equation}
By \eqref{eq:ratio-lower}, the ratio \(Lu(x)/u(x)\) also tends to
infinity as \(x\) approaches an endpoint of a gap from inside the gap.

\subsection{Smooth positive approximations}\label{subsec:smooth}

Choose a smooth function \(\zeta:\R\to[0,1]\) with \(\{\zeta>0\}=U\),
and a nondecreasing smooth function \(q_0:\R\to[0,1]\), equal to zero
on \((-\infty,1]\) and to one on \([2,\infty)\).
For \(\tau>0\), put \(\chi_\tau=q_0(\zeta/\tau)\).
The support of \(\chi_\tau\) is a compact subset of \(U\), and
\(\chi_\tau\) increases to \(1\) on \(U\) as \(\tau\) decreases to
zero.

For \(x\in F\), the functions
\[
 A_\tau(x)=\int_U\frac{\chi_\tau(y)}{|x-y|}\,dy
\]
are continuous in \(x\) and, by \eqref{eq:U-divergence} and monotone
convergence, increase to infinity as \(\tau\) decreases to zero. Since
\(F\) is compact, the convergence to infinity is uniform on \(F\).

Fix \(\epsilon>0\). Since \(u\) is continuous and vanishes on \(F\), it
is at most \(\epsilon/2\) in a neighborhood of \(F\), and the integrals
over the complement of this neighborhood are bounded uniformly for
\(x\in F\). Hence
\[
 \int_U\frac{\chi_\tau(y)(\epsilon-u(y))}{|x-y|}\,dy
 \ge\frac{\epsilon}{2}A_\tau(x)-C_\epsilon
 \longrightarrow\infty
 \qquad(\tau\to0),
\]
uniformly for \(x\in F\).
Take \(\epsilon_j=1/j\), and choose \(0<\tau_j\le1/j\) so that this
integral, with \(\epsilon=\epsilon_j\) and \(\tau=\tau_j\), is at
least \((R+1)\epsilon_j\) for every \(x\in F\).
Define
\begin{equation}\label{eq:vj}
 v_j=\chi_{\tau_j}u+(1-\chi_{\tau_j})\epsilon_j.
\end{equation}
These functions are positive and smooth on \([-1,1]\), and
\(Lv_j\ge(R+1)v_j\) on \(F\).

For each fixed \(x\in U\), we have \(v_j=u\) on a neighborhood of
\(x\) for all sufficiently large \(j\). Moreover \(v_j\to u\) in
\(L^1([-1,1])\) by bounded convergence, so the integrals over the
complement of that neighborhood converge. Thus, by
\eqref{eq:ratio-R},
\begin{equation}\label{eq:vj-limit}
 \frac{Lv_j(x)}{v_j(x)}\longrightarrow\frac{Lu(x)}{u(x)}>R+2
 \qquad(x\in U).
\end{equation}
Together with the bound on \(F\), this gives: for each fixed
\(x\in[-1,1]\),
\begin{equation}\label{eq:vj-lower}
 \frac{Lv_j(x)}{v_j(x)}\ge R+1
 \qquad\text{for all sufficiently large }j.
\end{equation}

\section{Zeros of Bernstein--Szeg\H{o} polynomials}\label{sec:nodes}

Let \(T_k\) be the Chebyshev polynomial of the first kind,
\(T_k(\cos\theta)=\cos(k\theta)\). Let
\(h(z)=\sum_{r=0}^{d}h_rz^r\) be a polynomial with real coefficients,
no zero in the closed unit disk, and \(h(0)>0\). Set
\[
 v(\cos\theta)=|h(e^{i\theta})|^{-1}\qquad(0\le\theta\le\pi),
\]
and, for \(n>d\),
\begin{equation}\label{eq:bs-polynomial}
 P_n(x)=\sum_{r=0}^{d}h_rT_{n-r}(x).
\end{equation}
Up to a constant factor, \(P_n\) is the orthogonal polynomial of degree
\(n\) for the weight \(v(x)^2(1-x^2)^{-1/2}\) on \([-1,1]\), a
Bernstein--Szeg\H{o} polynomial \cite[Section~2.6]{Szego}; we shall not
use orthogonality. In this section \(P_n\) is not monic. The Lebesgue
function depends only on the zeros of \(P_n\), and the formula
\(\ell_{k,n}(x)=P_n(x)/((x-x_{k,n})P_n'(x_{k,n}))\) is unaffected.

\begin{lemma}\label{lem:bs-nodes}
For all sufficiently large \(n\), the polynomial
\eqref{eq:bs-polynomial} has exactly \(n\) zeros, all simple and in
\((-1,1)\). For every fixed compact set \(K\subset(-1,1)\), the
Lebesgue function \(\lambda_n\) of these zeros satisfies
\begin{equation}\label{eq:bs-lebesgue}
 \lambda_n(x)\le\frac2\pi\log n+3-\frac{Lv(x)}{\pi v(x)}
 \qquad(x\in K,\ n\ge n_0(h,K)).
\end{equation}
\end{lemma}

\begin{proof}
The branch of \(\log h\) on the closed unit disk which is real at zero
is real on the real axis. Its imaginary part on the unit circle,
\(\psi(\theta)=\arg h(e^{i\theta})\), therefore satisfies
\(\psi(0)=\psi(\pi)=0\). Since
\(P_n(\cos\theta)=\Re\bigl(e^{in\theta}\,\overline{h(e^{i\theta})}\bigr)\),
\[
 P_n(\cos\theta)=|h(e^{i\theta})|\cos(n\theta-\psi(\theta)).
\]
For \(n>\|\psi'\|_\infty\), the function \(n\theta-\psi(\theta)\)
increases strictly from \(0\) to \(n\pi\) on \([0,\pi]\), so
\(P_n(\cos\theta)\) has exactly \(n\) zeros \(\theta_k\) in
\((0,\pi)\), all simple. The degree of \(P_n\) is exactly \(n\), since
\(h_0>0\). This proves the first assertion. At the zeros,
\begin{equation}\label{eq:bs-derivative}
 |P_n'(\cos\theta_k)|
 =|h(e^{i\theta_k})|
       \frac{n-\psi'(\theta_k)}{\sin\theta_k}.
\end{equation}

Put \(s=\theta-\psi(\theta)/n\), let \(\theta=\Theta_n(s)\) be the
inverse function, and set \(X_n(s)=\cos\Theta_n(s)\). The zeros of
\(P_n\) are the points \(X_n(s_k)\) with
\(s_k=(k-\tfrac12)\pi/n\), \(1\le k\le n\), and \(X_n\to\cos\) in
\(C^3([0,\pi])\). At a point \(x=X_n(s)\) which is not a zero of
\(P_n\), put \(\beta=|\cos(ns)|\). Formula \eqref{eq:bs-derivative}
gives
\begin{equation}\label{eq:lebesgue-sum}
 \lambda_n(x)=\frac{\beta}{nv(x)}
  \sum_{k=1}^n
  \frac{v(X_n(s_k))|X_n'(s_k)|}{|X_n(s)-X_n(s_k)|}.
\end{equation}

Define
\[
 E_n(s,t)=
 \frac{v(X_n(t))|X_n'(t)|}{|X_n(s)-X_n(t)|}
 -\frac{v(X_n(s))}{|s-t|}.
\]
For \(s\) in a fixed compact subinterval of \((0,\pi)\), the total
variation of \(E_n(s,\cdot)\) on \([0,\pi]\) is bounded uniformly in
\(n\) and \(s\). To see this for \(t\) near \(s\), write
\(X_n(t)-X_n(s)=(t-s)D_n(s,t)\). The function \(D_n\) is bounded away
from zero, and
\[
 A_n(s,t)=\frac{v(X_n(t))|X_n'(t)|}{|D_n(s,t)|}
\]
has uniformly bounded \(C^2\) norms, with \(A_n(s,s)=v(X_n(s))\).
Thus \(E_n(s,t)=\operatorname{sgn}(t-s)(A_n(s,t)-A_n(s,s))/(t-s)\) has
uniformly bounded \(C^1\) norms on each side of \(s\), with a bounded
jump at \(t=s\); at \(t=s\) we assign to \(E_n(s,\cdot)\) either
one-sided limit. For \(t\) away from \(s\), the denominators are
bounded away from zero. Put \(\Delta=\pi/n\). On each interval
\([(k-1)\Delta,k\Delta]\), the difference between
\(\Delta E_n(s,s_k)\) and the integral of \(E_n(s,\cdot)\) is at most
\(\Delta\) times the variation of \(E_n(s,\cdot)\) on that interval.
Summing over \(k\) gives
\[
 \left|\Delta\sum_{k=1}^n E_n(s,s_k)
       -\int_0^\pi E_n(s,t)\,dt\right|
 \le \Delta\operatorname{Var}_{[0,\pi]}E_n(s,\cdot)=O(1/n),
\]
uniformly in \(s\).

Changing variables \(y=X_n(t)\) in the integral over
\([0,\pi]\setminus(s-\epsilon,s+\epsilon)\) and letting
\(\epsilon\to0\) gives
\begin{equation}\label{eq:kernel-integral}
\begin{split}
 \int_0^\pi E_n(s,t)\,dt
 &=-Lv(x)+v(x)
   \log\frac{1-x^2}{X_n'(s)^2s(\pi-s)}\\
 &=-Lv(x)+v(x)\left[
  2\log(1-\psi'(\theta)/n)-\log(s(\pi-s))\right];
\end{split}
\end{equation}
the logarithms of \(\epsilon\) cancel, because the image of
\((s-\epsilon,s+\epsilon)\) under \(X_n\) extends to distance
\(|X_n'(s)|\epsilon+O(\epsilon^2)\) on both sides of \(x\).

Write
\[
 \tau=\frac{ns}{\pi}+\frac12=m+t,\qquad m=\lfloor\tau\rfloor,
 \quad0<t<1.
\]
Since \((s-s_k)n/\pi=\tau-k\), the definition of \(E_n\) and the
quadrature estimate turn \eqref{eq:lebesgue-sum} into
\[
 \lambda_n(x)=\frac \beta\pi\left[
 \sum_{k=1}^n\frac1{|\tau-k|}
 +\frac1{v(x)}\int_0^\pi E_n(s,t')\,dt'\right]+O(1/n).
\]
For \(x\in K\) and large \(n\) we have \(1\le m\le n-1\), and
\(\beta=\sin(\pi t)\). Splitting the sum at \(m\) gives
\[
 \sum_{k=1}^n\frac1{|\tau-k|}
 \le \log(m(n-m))+2+\frac1t+\frac1{1-t}.
\]
Also, uniformly for \(x\in K\),
\[
 \log(m(n-m))-\log(s(\pi-s))
 =2\log n-2\log\pi+O(1/n).
\]
Substituting these estimates and \eqref{eq:kernel-integral}, and using
\(\beta/t\le\pi\) and \(\beta/(1-t)\le\pi\), we obtain
\[
 \lambda_n(x)\le
 \beta\left[\frac2\pi\log n-\frac{Lv(x)}{\pi v(x)}
                  +\frac{2-2\log\pi}{\pi}\right]+2+O(1/n).
\]
For large \(n\) the expression in brackets is nonnegative, uniformly
on \(K\), so \(\beta\le1\) may be replaced by one. Since
\(2+(2-2\log\pi)/\pi<3\), this proves \eqref{eq:bs-lebesgue} at the
points of \(K\) which are not zeros of \(P_n\). At the zeros,
\(\lambda_n=1\), and \eqref{eq:bs-lebesgue} holds for large \(n\) as
well.
\end{proof}

\begin{lemma}\label{lem:approximation}
Every positive smooth function \(v\) on \([-1,1]\) is a limit in
\(C^1([-1,1])\) of functions of the form
\[
 \widetilde v(x)=|h(e^{i\arccos x})|^{-1},
\]
where \(h\) is a polynomial with real coefficients, no zero in the
closed unit disk, and \(h(0)>0\). Along such a sequence,
\(L\widetilde v/\widetilde v\) converges uniformly to \(Lv/v\).
\end{lemma}

\begin{proof}
Let \(q\) be a polynomial of degree \(d\) which is positive on
\([-1,1]\), and form
\[
 J(z)=z^d q\bigl((z+z^{-1})/2\bigr).
\]
This is a polynomial with real coefficients, and
\(|J(e^{i\theta})|=q(\cos\theta)>0\).
In the factorization of \(J\), replace every factor \(z-r\) with
\(|r|<1\) by \(1-\overline r z\), keeping the leading coefficient. The
resulting polynomial \(h\) has no zero in the closed unit disk and the
same modulus as \(J\) on the unit circle. Complex conjugate zeros are
replaced together, so the coefficients of \(h\) are real; replacing
\(h\) by \(-h\) if necessary, \(h(0)>0\). Thus
\[
 |h(e^{i\theta})|^{-1}=q(\cos\theta)^{-1}.
\]
Polynomials are dense in \(C^1([-1,1])\), as one sees by approximating
the derivative uniformly and integrating. Hence \(q\) can be chosen
arbitrarily close to \(1/v\) in \(C^1([-1,1])\), and in particular
positive on \([-1,1]\). Since
\(w\mapsto1/w\) is continuous in \(C^1\) on functions with a positive
lower bound, \(1/q\) is then arbitrarily close to \(v\) in
\(C^1([-1,1])\), and the last assertion follows from
\eqref{eq:L-bound}.
\end{proof}

\section{Proof of Theorem~\ref{thm:nonuniform}}\label{sec:array}

Fix \(M>0\), and carry out the construction of
Section~\ref{sec:weight} with \(R=\pi(M+4)\).
By Lemma~\ref{lem:approximation}, for each \(j\ge2\) there is a
polynomial \(h_j\) as in Section~\ref{sec:nodes} such that
\(\widetilde v_j(\cos\theta)=|h_j(e^{i\theta})|^{-1}\) satisfies
\begin{equation}\label{eq:hj}
 \left\|\frac{L\widetilde v_j}{\widetilde v_j}
                 -\frac{Lv_j}{v_j}\right\|_\infty<\frac12.
\end{equation}
Let \(I_j=[-1+1/j,1-1/j]\). Choose a strictly increasing sequence of
integers \(N_j\), \(j\ge2\), such that \(N_j>\deg h_j\) and both
assertions of Lemma~\ref{lem:bs-nodes} hold for \(h=h_j\),
\(K=I_j\), and all \(n\ge N_j\). For
\(N_j\le n<N_{j+1}\), let the \(n\)-th row consist of the \(n\) zeros
of the polynomial \eqref{eq:bs-polynomial} with \(h=h_j\). For
\(n<N_2\), let the \(n\)-th row consist of the zeros of \(T_n\).

Fix \(x\in(-1,1)\). The index \(j\) with \(N_j\le n<N_{j+1}\) tends to
infinity with \(n\), and \(x\in I_j\) for all large \(j\). Equations
\eqref{eq:vj-lower} and \eqref{eq:hj} give
\(L\widetilde v_j(x)/\widetilde v_j(x)\ge R+1/2\) for all large \(j\).
Hence \eqref{eq:bs-lebesgue} gives, for all sufficiently large \(n\),
\[
 \lambda_n(x)\le\frac2\pi\log n+3-\frac{R+1/2}{\pi}
 <\frac2\pi\log n-M.
\]
This proves Theorem~\ref{thm:nonuniform}(i).

For part~(ii), equations \eqref{eq:vj-limit}, \eqref{eq:bs-lebesgue},
and \eqref{eq:hj} give, at every fixed \(x\in U\),
\begin{equation}\label{eq:limsup-U}
 \limsup_{n\to\infty}
 \left(\lambda_n(x)-\frac2\pi\log n\right)
 \le3+\frac1{2\pi}-\frac{Lu(x)}{\pi u(x)}.
\end{equation}
Choose a gap \((b,c)\). By \eqref{eq:ratio-lower},
\(Lu(x)/u(x)\to+\infty\) as \(x\) decreases to \(b\). Given a finite
\(C\), there is therefore a nonempty interval \((b,b+\sigma)\) on which
the right side of \eqref{eq:limsup-U} is less than \(-C-1\). This
interval is disjoint from \(G_C\), so \(G_C\) is not dense. This proves
Theorem~\ref{thm:nonuniform}(ii).

\begin{proof}[Proof of Corollary~\ref{cor:interval-constant}]
Suppose that such a \(C\) exists. If \(G_{C+1}\) is disjoint from some
nondegenerate compact interval \(K_0\subset(-1,1)\), then the closed
sets
\[
 Z_N=\{x\in K_0:\lambda_n(x)\le(2/\pi)\log n-C-1
                    \text{ for all }n\ge N\},
 \qquad N=1,2,\ldots,
\]
cover \(K_0\). By Baire's theorem, one of them contains a
nondegenerate compact interval \(I\). Then
\(\sup_I\lambda_n\le(2/\pi)\log n-C-1\) for all \(n\ge N\), which
contradicts the assumed lower bound on \(I\) for large \(n\).
Thus \(G_{C+1}\) is dense, contrary to
Theorem~\ref{thm:nonuniform}(ii).
\end{proof}

\section*{Formalization}

A Lean 4 formalization of Theorems~\ref{thm:main}
and~\ref{thm:nonuniform} and of
Corollaries~\ref{cor:positive-measure}
and~\ref{cor:interval-constant}, built on Mathlib, is available at
\url{https://doi.org/10.5281/zenodo.22646508}.
The file \path{Erdos1132/Theorems.lean} contains the four statements,
under the names
\begin{center}
\texttt{theorem1},\quad \texttt{theorem2},\quad
\texttt{positive\_measure\_lower\_bound},\quad
\texttt{no\_uniform\_interval\_constant}.
\end{center}
The formalization includes a proof of
Proposition~\ref{prop:tao}, and so does not rely on \cite{Tao}; it uses
no additional axioms.

\section*{Use of generative AI}

GPT-6 Astra proposed the proofs of Theorems~\ref{thm:main}
and~\ref{thm:nonuniform}, drafted the manuscript, and generated the
Lean formalization.
The author checked the arguments, completed the final manuscript, and takes
full responsibility for the content.

\end{document}